\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A compact homogeneous metric space whose Lipschitz-free space does not contain its countable l1-sum},
  pdfsubject={Functional analysis},pdflang={en}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathcal{F}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\norm}[1]{\lVert #1\rVert}

\title[A homogeneous counterexample for Lipschitz-free spaces]
  {A compact homogeneous metric space whose Lipschitz-free space does not contain its countable $\ell_1$-sum}
\author[Samir Hamad]{Samir Hamad}
\address{Mathematisches Seminar, Christian-Albrechts-Universit\"at zu Kiel, Kiel, Germany}
\email{hamad@math.uni-kiel.de}
\date{29 November 2026}

\begin{document}

\begin{abstract}
We construct an infinite compact abelian group \(M\) with a compatible
translation-invariant metric such that its Lipschitz-free space contains no
isomorphic copy of its countable \(\ell_1\)-sum. More precisely, for every
\(D\ge1\) and all sufficiently large \(r\), there is no linear embedding
of \(\ell_1^r(\mathcal F(M))\) into \(\mathcal F(M)\) with distortion
at most \(D\).
\end{abstract}
\maketitle

\section{Introduction}

Let \((X,d,o)\) be a pointed metric space. Its real Lipschitz-free space
\(\F(X)\) is the closed linear span of the evaluation functionals
\(\delta_x\) in \(\Lip_0(X)^*\), where \(\Lip_0(X)\) consists of the
real-valued Lipschitz functions vanishing at \(o\), with the Lipschitz
constant as norm. Thus \(\delta_o=0\) and
\(\norm{\delta_x-\delta_y}=d(x,y)\). If \(Y\) is a Banach space and
\(f\colon X\to Y\) is Lipschitz with \(f(o)=0\), there is a unique
bounded linear operator \(\widehat f\colon\mathcal F(X)\to Y\) such that
\(\widehat f(\delta_x)=f(x)\) for every \(x\in X\), and
\(\|\widehat f\|=\operatorname{Lip}(f)\);~\cite[p.~92]{Godefroy2015}. All Banach spaces below are real.

For every infinite metric space \(M\), the Lipschitz-free space
\(\mathcal F(M)\) contains a complemented subspace isomorphic to
\(\ell_1\);~\cite[Theorem~1(i)]{CuthDouchaWojtaszczyk}. Kaufmann \cite[Theorem~3.1]{Kaufmann} proved that for every Banach space
\(X\), the space \(\F(X)\) is isomorphic to the countable \(\ell_1\)-sum
of copies of itself. Aliaga and Medina established the same result for
nets in Banach spaces \cite[Theorem~3.6]{AliagaMedina}. They asked whether
the conclusion holds for every infinite metric space \(M\), and in particular
whether it holds whenever \(M\) is homogeneous \cite[Question~2]{AliagaMedina}.
Here homogeneity means that the full isometry group acts transitively on \(M\).
The following theorem answers both parts of their question in the negative.
We write \(\ell_1^r(E)\) for the \(\ell_1\)-sum of \(r\) copies of \(E\).
The distortion of a linear embedding \(T\) is
\(\norm{T}\,\norm{T^{-1}}\), where the inverse is defined on the range of \(T\).

\begin{theorem}\label{thm:main}
There is an infinite compact abelian group \(M\) with a compatible
translation-invariant metric such that \(E=\F(M)\) has the following property.
For every \(D\ge1\) there is an \(r_0\in\N\) such that, for \(r\ge r_0\),
no linear embedding of \(\ell_1^r(E)\) into \(E\) has distortion at most
\(D\). In particular, \(E\) contains no subspace isomorphic to
\(\ell_1(\N;E)\).
\end{theorem}

\section{Finite groups of large distortion}

For a finite metric space \((V,\sigma)\), write \(c_1(V,\sigma)\) for the
infimum of the bi-Lipschitz distortions of its embeddings into \(\ell_1\).
The following lemma is a consequence of the estimate of Mendel and Naor
\cite[Remark~7.5]{MendelNaor} for the \(\ell_1\)-distortion of finite
grids equipped with the maximum metric. For completeness, we give a
direct proof using expander graphs. A finite graph with vertex set \(V\)
has edge expansion at least \(h\)
if, for every \(A\subseteq V\) with \(0<|A|\le |V|/2\), at least
\(h|A|\) edges join \(A\) to \(V\setminus A\).

\begin{lemma}\label{lem:expander}
There are finite abelian groups \(H_n\), \(n\ge2\), with
translation-invariant metrics \(b_n\) of minimum positive distance one,
such that the metrics \(\sigma_n=b_n^{1/n}\) satisfy
\(c_1(H_n,\sigma_n)\to\infty\) as \(n\to\infty\).
\end{lemma}

\begin{proof}
By Kassabov's theorem \cite{Kassabov}, there exist constants \(q\ge3\)
and \(h>0\) and a family of finite Cayley graphs of alternating groups
with arbitrarily many vertices, each of degree at most \(q\) and edge
expansion at least \(h\).

Fix \(n\ge 2\). Choose a graph \(G_n=(V_n,\mathcal E_n)\) from this
family with \(v:=|V_n|\) large enough that
\[
  r_n := \left\lfloor \tfrac12 \log_q v \right\rfloor - 1 \ge n^n.
\]
Let \(d_n\) denote the graph metric on \(V_n\), so that \(d_n(x,y)\)
is the number of edges in a shortest path from \(x\) to \(y\).
By the \(L_1\)-valued Poincar\'e inequality
\cite[Theorem~4.7]{Ostrovskii}, every map \(g\colon V_n\to\ell_1\)
satisfies
\[
  \frac{1}{v^2}
  \sum_{x,y\in V_n} \norm{g(x)-g(y)}_1
  \le
  \frac{2}{hv}
  \sum_{\{x,y\}\in\mathcal E_n} \norm{g(x)-g(y)}_1.
\]
Now let \(g\colon(V_n,d_n^{1/n})\to\ell_1\) be an embedding of distortion
\(D\), normalized so that \(\Lip(g)=1\). For every edge
\(\{x,y\}\in\mathcal E_n\), we have \(\norm{g(x)-g(y)}_1\le1\).
Since \(2\lvert\mathcal E_n\rvert\le qv\), the right-hand side is at most \(q/h\).
A graph ball of radius \(r_n\) has at most \(q^{r_n+1}\le\sqrt{v} \leq v/2\)
vertices. Thus each \(x\) has at least
\(v/2\) choices of \(y\) with \(d_n(x,y)>r_n\), giving at least \(v^2/2\)
such ordered pairs. Since \(\operatorname{Lip}(g^{-1})=D\), each of
these pairs satisfies
\[
  \|g(x)-g(y)\|_1
  \ge \frac{d_n(x,y)^{1/n}}{D}
  \ge \frac{r_n^{1/n}}{D}.
\]
Their contribution to the average, together with the upper bound from
the Poincar\'e inequality, gives
\[
  \frac{r_n^{1/n}}{2D}
  \le \frac{1}{v^2}\sum_{x,y\in V_n}\|g(x)-g(y)\|_1
  \le \frac{q}{h}.
\]
Taking the infimum over all such embeddings and using \(r_n\ge n^n\),
we obtain \(c_1(V_n,d_n^{1/n})\ge (h/2q)\,r_n^{1/n}\ge (h/2q)\,n\).
Put \(L_n=\diam(V_n,d_n)\) and
\(H_n=(\Z/(2L_n+1)\Z)^{V_n}\). Give the cyclic group
\(C_n=\mathbb Z/(2L_n+1)\mathbb Z\) its cycle metric \(d_{\mathrm{cyc}}\).
For \(a,b\in C_n\), represented by integers in \(\{0,\ldots,2L_n\}\),
this is the length of the shorter of the two paths around the cycle:
\[
  d_{\mathrm{cyc}}(a,b)
  =\min\bigl\{|a-b|,\,2L_n+1-|a-b|\bigr\}.
\]
On the product group \(H_n=C_n^{V_n}\), define the metric \(b_n\) by
\[
  b_n(x,y)=\max_{v\in V_n}d_{\mathrm{cyc}}(x_v,y_v),
  \qquad x=(x_v)_{v\in V_n},\quad y=(y_v)_{v\in V_n}.
\]
The metric \(b_n\) is translation-invariant and has minimum positive
distance one. Define \(\Phi_n\colon V_n\to H_n\) by
\[
  \Phi_n(x)_v=d_n(x,v)\pmod{2L_n+1}\qquad (v\in V_n).
\]
Fix \(x,y\in V_n\). For each \(v\in V_n\), the entries \(d_n(x,v)\)
and \(d_n(y,v)\) both lie in \([0,L_n]\), so their cycle distance is
\(\lvert d_n(x,v)-d_n(y,v)\rvert\). By the triangle inequality this
is at most \(d_n(x,y)\). Now take the coordinate indexed by \(x\)
itself. In that coordinate the vector \(\Phi_n(x)\) has entry
\(d_n(x,x)=0\), while \(\Phi_n(y)\) has entry \(d_n(y,x)=d_n(x,y)\).
Their distance in this coordinate is therefore exactly \(d_n(x,y)\).
Taking the maximum over all coordinates gives
\(b_n(\Phi_n(x),\Phi_n(y))=d_n(x,y)\), so \(\Phi_n\) is an isometric
embedding. The map remains isometric after both metrics are
raised to the power \(1/n\). Restricting any embedding of
\((H_n,\sigma_n)\) into \(\ell_1\) to \(\Phi_n(V_n)\) gives
\(c_1(H_n,\sigma_n)\ge c_1(V_n,d_n^{1/n})\ge (h/2q)n\).
\end{proof}

\section{A homogeneous product and its free space}

For each \(n\) use the identity \(0_n\) as base point of \(H_n\) and
write \(E_n=\F(H_n,\sigma_n)\) and \(\Delta_n=\diam(H_n,\sigma_n)\ge1\).
Take \(a_2=1\) and set \(a_{n+1}=a_n/(4\Delta_{n+1})\).
On the product group \(M=\prod_{n\ge2}H_n\), with identity \(o\), put
\[
 d(x,y)=\sup_{n\ge2} a_n\sigma_n(x_n,y_n).
\]
This is a translation-invariant metric. If \(j\) is the first index at
which \(x\) and \(y\) differ, then
\begin{equation}\label{eq:scales}
 d(x,y)=a_j\sigma_j(x_j,y_j),\qquad
 \sum_{n>j}a_n\Delta_n\le a_j/3 .
\end{equation}
Indeed, \(a_{n+1}\Delta_{n+1}=a_n/4\) and \(a_{n+1}\le a_n/4\), whereas
\(\sigma_j(x_j,y_j)\ge1\). It follows that agreement on long prefixes gives
arbitrarily small distances, while disagreement on any fixed finite prefix
gives a positive lower bound. Thus \(d\) induces the product topology.
In particular, \(M\) is infinite and compact, and translations act
transitively by isometries.

Let \(P_n=\prod_{2\le j<n}H_j\), with \(P_2\) consisting of the empty
prefix. Form the Banach space
\[
 S=\left(\bigoplus_{n\ge2}\bigoplus_{p\in P_n} E_n\right)_{\ell_1}.
\]
We denote its \((n,p)\)-th coordinate inclusion by \(\iota_{n,p}\).
In particular, the multiplicity of each level is finite.

\begin{lemma}\label{lem:product}
There is an isomorphism \(J\colon\F(M)\to S\) with
\(\norm J\le5/3\) and \(\norm{J^{-1}}\le1\).
\end{lemma}

\begin{proof}
For \(x=(x_n)_{n\ge 2}\in M=\prod_{n\ge 2}H_n\), write
\(x_{<n}=(x_2,\ldots,x_{n-1})\in P_n\) for its prefix, with
\(x_{<2}\) the empty prefix. Define \(f\colon M\to S\) by
\[
  f(x)=\sum_{n\ge 2} a_n\,\iota_{n,x_{<n}}(\delta_{x_n}).
\]
Here \(\delta_{x_n}\in E_n\) is the evaluation functional at
\(x_n\in H_n\), and \(\iota_{n,x_{<n}}\colon E_n\to S\) is the
canonical inclusion into the summand indexed by \((n,x_{<n})\).
The sum converges absolutely by \eqref{eq:scales}, and \(f(o)=0\).
Let \(x,y\in M\) be distinct and set \(j=\min\{n\ge 2:x_n\ne y_n\}\).
For \(n<j\), we have \(x_{<n}=y_{<n}\) and \(x_n=y_n\), so the
corresponding terms cancel in \(f(x)-f(y)\). Writing
\(p=x_{<j}=y_{<j}\), we obtain
\[
  \bigl\|a_j\,\iota_{j,p}(\delta_{x_j}-\delta_{y_j})\bigr\|_S
  = a_j\|\delta_{x_j}-\delta_{y_j}\|_{E_j}
  = a_j\sigma_j(x_j,y_j)
  = d(x,y).
\]
For \(n>j\), the prefixes \(x_{<n}\) and \(y_{<n}\) differ at
coordinate \(j\). Hence \(\iota_{n,x_{<n}}(\delta_{x_n})\) and
\(\iota_{n,y_{<n}}(\delta_{y_n})\) lie in different summands of the
\(\ell_1\)-sum \(S\), so their norms add when we take the difference.
Since \(\|\delta_u\|_{E_n}=\sigma_n(u,0_n)\le\Delta_n\) for every
\(u\in H_n\), we have
\[
  \bigl\|a_n\iota_{n,x_{<n}}(\delta_{x_n})
        -a_n\iota_{n,y_{<n}}(\delta_{y_n})\bigr\|_S
  = a_n\bigl(\sigma_n(x_n,0_n)+\sigma_n(y_n,0_n)\bigr)
  \le 2a_n\Delta_n.
\]
Summing over \(n>j\) and using \(\sum_{n>j}a_n\Delta_n\le a_j/3\),
we obtain
\[
  \|f(x)-f(y)\|_S
  \le d(x,y)+2\sum_{n>j}a_n\Delta_n
  \le d(x,y)+\tfrac23 a_j
  \le \tfrac53 d(x,y),
\]
where the last inequality follows from
\(d(x,y)=a_j\sigma_j(x_j,y_j)\ge a_j\), since \(x_j\ne y_j\)
and the minimum positive \(\sigma_j\)-distance is one.
Thus \(\operatorname{Lip}(f)\le 5/3\). By the universal property of
\(\mathcal F(M)\), the map \(f\) induces a unique bounded linear
operator \(J=\widehat f\colon\mathcal F(M)\to S\) satisfying
\(J(\delta_x)=f(x)\) for all \(x\in M\), with
\(\|J\|=\operatorname{Lip}(f)\le 5/3\).
Fix \(n\ge 2\) and \(p\in P_n=\prod_{2\le k<n}H_k\).
Since \(p\) specifies precisely the coordinates indexed by \(k<n\),
appending \(u\in H_n\) gives a prefix \(pu\in P_{n+1}\) with
\(n\)-th coordinate \(u\). Write \(\bar p\) and \(\overline{pu}\)
for the points of \(M\) obtained by filling the remaining coordinates
with their respective identity elements. Define
\[
  T_{n,p}\colon (H_n,\sigma_n)\longrightarrow\mathcal F(M),
  \qquad
  T_{n,p}(u)=\frac{\delta_{\overline{pu}}-\delta_{\bar p}}{a_n}.
\]
Since \(\overline{p0_n}=\bar p\), we have \(T_{n,p}(0_n)=0\).
For \(u,v\in H_n\), the points \(\overline{pu}\) and \(\overline{pv}\)
have the same prefix \(p\) before coordinate \(n\) and the same
identity coordinates after it. Thus only coordinate \(n\) can
contribute to their distance, and we obtain
\[
  \|T_{n,p}(u)-T_{n,p}(v)\|_{\mathcal F(M)}
  =\frac{d(\overline{pu},\overline{pv})}{a_n}
  =\frac{a_n\sigma_n(u,v)}{a_n}
  =\sigma_n(u,v).
\]
Hence \(T_{n,p}\) is an isometric embedding.
By the universal property of \(E_n=\mathcal F(H_n,\sigma_n)\),
there is a unique bounded linear map
\(\widehat T_{n,p}\colon E_n\to\mathcal F(M)\) satisfying
\[
  \widehat T_{n,p}(\delta_u)
    =\frac{\delta_{\overline{pu}}-\delta_{\bar p}}{a_n}
    \qquad (u\in H_n),
\]
and \(\|\widehat T_{n,p}\|=\operatorname{Lip}(T_{n,p})=1\).
For \(\mu=(\mu_{n,p})_{n\ge 2,\,p\in P_n}\in S\), with
\(\mu_{n,p}\in E_n\), define
\[
  R\colon S\longrightarrow\mathcal F(M),\qquad
  R\mu=\sum_{n\ge 2}\sum_{p\in P_n}\widehat T_{n,p}(\mu_{n,p}).
\]
Since \(S\) carries the \(\ell_1\)-sum norm,
\[
  \sum_{n\ge 2}\sum_{p\in P_n}
    \|\widehat T_{n,p}(\mu_{n,p})\|_{\mathcal F(M)}
  \le \sum_{n\ge 2}\sum_{p\in P_n}\|\mu_{n,p}\|_{E_n}
  =\|\mu\|_S.
\]
Thus the series converges absolutely in \(\mathcal F(M)\) and
defines a linear operator satisfying \(\|R\mu\|\le\|\mu\|_S\).
In particular, \(\|R\|\le 1\). For \(x=(x_n)_{n\ge 2}\in M\), set \(x^{(1)}=o\) and, for \(N\ge 2\),
let
\[
  x^{(N)}=(x_2,\ldots,x_N,0_{N+1},0_{N+2},\ldots)\in M.
\]
For each \(n\ge 2\), put \(p=x_{<n}\). Completing \(p\) with identity
coordinates gives \(\bar p=x^{(n-1)}\), while appending \(x_n\) before
completing gives \(\overline{p x_n}=x^{(n)}\). By the definition of \(R\),
\[
  R\!\left(a_n\,\iota_{n,p}(\delta_{x_n})\right)
  = a_n\,\widehat T_{n,p}(\delta_{x_n})
  = a_n\,\frac{\delta_{\overline{p x_n}}-\delta_{\bar p}}{a_n}
  = \delta_{x^{(n)}}-\delta_{x^{(n-1)}}.
\]
Summing over \(2\le n\le N\) gives the telescoping identity
\[
  R\!\left(\sum_{n=2}^{N}a_n\,\iota_{n,x_{<n}}(\delta_{x_n})\right)
  = \sum_{n=2}^{N}
      \bigl(\delta_{x^{(n)}}-\delta_{x^{(n-1)}}\bigr)
  = \delta_{x^{(N)}}-\delta_o
  = \delta_{x^{(N)}},
\]
since \(\delta_o=0\). The points \(x^{(N)}\) and \(x\) agree through
coordinate \(N\), so by \eqref{eq:scales},
\[
  \|\delta_{x^{(N)}}-\delta_x\|_{\mathcal F(M)}
  = d(x^{(N)},x)
  \le \sum_{n>N}a_n\Delta_n
  \le \frac{a_N}{3}
  \longrightarrow 0.
\]
The partial sums defining \(f(x)\) converge in \(S\). By continuity of
\(R\), we have \(RJ\delta_x=R(f(x))=\delta_x\) for every \(x\in M\).
The vectors \(\delta_x\) span a dense subspace of \(\F(M)\), so
\(RJ=I_{\F(M)}\). Conversely, fix \(n\ge 2\), \(p\in P_n\), and \(u\in H_n\).
In \(f(\overline{pu})-f(\bar p)\), the terms with index \(k<n\)
cancel because the two points have the same prefix \(p\). For \(k>n\),
both terms vanish since \(\delta_{0_k}=0\). Thus
\(f(\overline{pu})-f(\bar p)=a_n\iota_{n,p}(\delta_u)\), and hence
\[
  JR\bigl(\iota_{n,p}(\delta_u)\bigr)
  =\frac{J\delta_{\overline{pu}}-J\delta_{\bar p}}{a_n}
  =\frac{f(\overline{pu})-f(\bar p)}{a_n}
  =\iota_{n,p}(\delta_u).
\]
These vectors span a dense subspace of \(S\), so \(JR=I_S\) by
continuity. Therefore \(J^{-1}=R\) and \(\|J^{-1}\|\le 1\).
\end{proof}

\section{Factorization on finite snowflakes}\label{sec:factor}

\begin{lemma}\label{lem:factor}
Let \((X,d,o)\) be a finite pointed metric space, let
\(0<\alpha\le\tfrac12\), and let \(Y\) be a normed space of dimension
\(k\ge1\). Every linear operator \(T\colon\F(X,d^\alpha)\to Y\) admits a
factorization
\[
 \F(X,d^\alpha)\ \xrightarrow{\ A\ }\ \ell_1^L\
 \xrightarrow{\ B\ }\ Y,\qquad T=BA,
\]
for some \(L\in\N\), with \(\norm{B}\le1\) and
\(\norm{A}\le48(4\cdot5^k)^\alpha\norm{T}\).
\end{lemma}

\begin{proof}
The assertion is immediate for \(T=0\). By rescaling, assume that
\(\norm{T}=1\). Put \(f(x)=T\delta_x\). Then \(f(o)=0\) and
\(\norm{f(x)-f(y)}\le d(x,y)^\alpha\).

For each dyadic scale \(s=2^j\), \(j\in\Z\), choose a maximal
\(s\)-separated subset \(D_s\) of \(f(X)\). For \(a\in D_s\), put
\[
 U_{s,a}=\{x\in X:\norm{f(x)-a}<2s\},\qquad
 w_{s,a}(x)=\min\{s^{1/\alpha},d(x,X\setminus U_{s,a})\},
\]
where \(d(x,\varnothing)=+\infty\). Write
\(w_s(x)=(w_{s,a}(x))_{a\in D_s}\). For each \(x\), maximality gives an
\(a\in D_s\) with \(\norm{f(x)-a}\le s\). If \(y\notin U_{s,a}\), then
\(\norm{f(x)-f(y)}\ge s\), whence \(d(x,y)\ge s^{1/\alpha}\). Thus
\(\norm{w_s(x)}_1\ge s^{1/\alpha}\), and we may define the probability
vector \(\theta_s(x)=w_s(x)/\norm{w_s(x)}_1\).

Fix \(x\in X\), and let \(Z_s(x)\) be the set of points \(z\) in the
chosen \(s\)-separated net for which \((w_s(x))_z>0\).
By the definition of \(w_s\), each \(z\in Z_s(x)\) satisfies
\(\|z-f(x)\|<2s\). The open balls \(B_Y(z,s/2)\),
\(z\in Z_s(x)\), are pairwise disjoint, since their centers are at
least \(s\) apart. By the triangle inequality, each of these balls lies
in \(B_Y(f(x),5s/2)\). Fix a Lebesgue measure \(\operatorname{vol}\)
on the real \(k\)-dimensional space \(Y\). Comparing volumes gives
\[
  |Z_s(x)|\le
  \frac{\operatorname{vol} B_Y(f(x),5s/2)}
       {\operatorname{vol} B_Y(0,s/2)}
  =5^k.
\]
Hence at most \(5^k\) coordinates of \(w_s(x)\) are positive. Each weight is \(1\)-Lipschitz
with respect to \(d\), and at most \(2\cdot5^k\) coordinates contribute
to \(w_s(x)-w_s(y)\). For nonzero vectors \(p,q\) in an \(\ell_1\)-space,
\[
 \left\|\frac{p}{\norm{p}_1}-\frac{q}{\norm{q}_1}\right\|_1
 \le\frac{2\norm{p-q}_1}{\min\{\norm{p}_1,\norm{q}_1\}}.
\]
Since probability vectors are at distance at most two, we obtain
\begin{equation}\label{eq:partition}
 \norm{\theta_s(x)-\theta_s(y)}_1
 \le\min\!\left\{2,\frac{4\cdot5^k}{s^{1/\alpha}}\,d(x,y)\right\}.
\end{equation}

To pass between consecutive scales, set
\(f_s(x)=\sum_{a\in D_s}\theta_{s,a}(x)a\) and define
\(h_s(x)\in\ell_1(D_s\times D_{2s})\) by
\[
 h_s(x)_{a,b}=6s\,\theta_{s,a}(x)\theta_{2s,b}(x).
\]
If this coordinate is positive for some \(x\), then
\(\norm{a-b}\le\norm{a-f(x)}+\norm{f(x)-b}<6s\). For such pairs put
\(B_se_{a,b}=(a-b)/(6s)\), and put \(B_se_{a,b}=0\) for all other
pairs. This defines a linear contraction
\(B_s\colon\ell_1(D_s\times D_{2s})\to Y\), and for every \(x\in X\) we have
\begin{equation}\label{eq:telescoping}
 B_sh_s(x)=f_s(x)-f_{2s}(x).
\end{equation}
The \(\ell_1\)-distance between two product probability vectors is at most
the sum of the distances between their respective factors and is itself at
most two. Hence, for \(t=d(x,y)>0\), \eqref{eq:partition} gives
\[
 \norm{h_s(x)-h_s(y)}_1
 \le12s\min\!\left\{1,\frac{4\cdot5^k t}{s^{1/\alpha}}\right\}.
\]
Set \(u=(4\cdot 5^k t)^\alpha\). For every \(s\in 2^{\mathbb Z}\), set
\[
  b_s=s\min\!\left\{1,\left(\frac{u}{s}\right)^{1/\alpha}\right\}.
\]
The preceding estimate gives \(\|h_s(x)-h_s(y)\|_1\le 12b_s\).
It therefore suffices to bound \(\sum_{s\in 2^{\mathbb Z}} b_s\).
Choose \(m\in\mathbb Z\) so that
\(2^m\le u<2^{m+1}\). For \(j\le m\), we have
\((u/2^j)^{1/\alpha}\ge 1\). Hence
\[
  \sum_{\substack{j\in\mathbb Z\\2^j\le u}}
    2^j\min\!\left\{1,\left(\frac{u}{2^j}\right)^{1/\alpha}\right\}
  = \sum_{j=-\infty}^{m}2^j
  = 2^m\sum_{r=0}^{\infty}2^{-r}
  = 2^{m+1}
  \le 2u.
\]
For \(s>u\), the inequality \(u/s<1\) gives
\[
  b_s=s\min\!\left\{1,\left(\frac{u}{s}\right)^{1/\alpha}\right\}
      =s\left(\frac{u}{s}\right)^{1/\alpha}
      =u\left(\frac{u}{s}\right)^{1/\alpha-1}.
\]
The smallest dyadic scale above \(u\) is \(s_0=2^{m+1}\).
Since \(1/\alpha-1\ge 1\), we have \(b_{s_0}\le u\). Moreover,
\[
  b_{2s}=2s\left(\frac{u}{2s}\right)^{1/\alpha}
        =2^{1-1/\alpha}b_s\le \tfrac12 b_s.
\]
Therefore
\[
  \sum_{\substack{s\in 2^{\mathbb Z}\\s>u}} b_s
  =\sum_{r=0}^{\infty} b_{2^r s_0}
  \le u\sum_{r=0}^{\infty}2^{-r}=2u.
\]
Combining the bounds for \(s\le u\) and \(s>u\) gives
\begin{equation}\label{eq:sumscale}
  \sum_{s\in 2^{\mathbb Z}}\|h_s(x)-h_s(y)\|_1
  \le 12(2u+2u)
  =48(4\cdot 5^k)^\alpha d(x,y)^\alpha .
\end{equation}

Since \(f(X)\) is finite and contains at least two points, we may choose
a dyadic \(s_-\) such that \(2s_-\) is smaller than the least positive
distance in \(f(X)\). Then \(D_{s_-}=f(X)\) and \(f_{s_-}=f\).
Choose a dyadic \(s_+>\diam f(X)\). The set \(D_{s_+}\) is a singleton,
so \(f_{s_+}\) is constant. Let \(I=\{2^j:j\in\mathbb Z,\ s_-\le 2^j<s_+\}\) and
\(L=\sum_{s\in I}|D_s|\,|D_{2s}|\). Identify
\[
  \ell_1^L \quad\text{with}\quad
  \Bigl(\bigoplus_{s\in I}\ell_1(D_s\times D_{2s})\Bigr)_{\ell_1}.
\]
Define \(H\colon (X,d^\alpha)\to\ell_1^L\) and \(B\colon\ell_1^L\to Y\) by
\[
  H(x)=\bigl(h_s(x)-h_s(o)\bigr)_{s\in I},
  \qquad B(z)=\sum_{s\in I}B_s(z_s),
\]
where \(z=(z_s)_{s\in I}\in\ell_1^L\) and \(z_s\in\ell_1(D_s\times D_{2s})\).
Since each \(B_s\) is a contraction,
\(\|B(z)\|_Y\le\sum_{s\in I}\|z_s\|_1=\|z\|_1\), so \(\|B\|\le 1\).
Summing \eqref{eq:telescoping} over \(s\in I\) gives
\[
 BH(x)=f_{s_-}(x)-f_{s_-}(o)
       -\bigl(f_{s_+}(x)-f_{s_+}(o)\bigr)=f(x),
\]
since \(f_{s_-}=f\), \(f(o)=0\), and \(f_{s_+}\) is constant.
By \eqref{eq:sumscale}, the Lipschitz constant of \(H\) with respect to
\(d^\alpha\) is at most \(48(4\cdot5^k)^\alpha\). Taking
\(A=\widehat H\) gives \(BA\delta_x=T\delta_x\) for all \(x\in X\).
Since the \(\delta_x\) span \(\F(X,d^\alpha)\), it follows that \(BA=T\).
For general nonzero \(T\), apply this construction to \(T/\norm{T}\)
and multiply its first factor by \(\norm{T}\).
\end{proof}
\begin{corollary}\label{cor:tail}
For every integer \(k\ge1\) there is an integer \(N=N(k)\ge2\) such that, with
\[
 Z_N=\left(\bigoplus_{m>N}\bigoplus_{p\in P_m} E_m\right)_{\ell_1},
\]
every contraction \(W\colon Z_N\to\ell_\infty^k\) factors through
\(\ell_1\) as \(W=BA\) with \(\norm A\le96\) and \(\norm B\le1\).
\end{corollary}

\begin{proof}
Choose \(N\ge 2\) so that \((4\cdot 5^k)^{1/m}\le 2\) for all \(m>N\),
and let \(W\colon Z_N\to\ell_\infty^k\) be a contraction.
Set \(I_N=\{(m,p):m>N,\ p\in P_m\}\). For \(i=(m,p)\in I_N\), let
\(\iota_i\colon E_m\to Z_N\) be the coordinate inclusion. Then
\(W_i=W\iota_i\colon E_m\to\ell_\infty^k\) satisfies \(\|W_i\|\le 1\).
Since \(E_m=\mathcal F(H_m,b_m^{1/m})\), Lemma~\ref{lem:factor}
with \(\alpha=1/m\) gives a factorization
\[
  E_m\xrightarrow{A_i}\ell_1^{L_i}\xrightarrow{B_i}\ell_\infty^k,
  \qquad W_i=B_iA_i,
\]
where \(\|A_i\|\le 48(4\cdot 5^k)^{1/m}\|W_i\|\le 96\) and
\(\|B_i\|\le 1\).

Let \(\Gamma=\{(i,r):i\in I_N,\ r\in\{1,\ldots,L_i\}\}\).
Writing \(z\in\ell_1(\Gamma)\) as \(z=(z_i)_{i\in I_N}\), with
\(z_i\in\ell_1^{L_i}\), define
\[
  \begin{aligned}
    A&\colon Z_N\to\ell_1(\Gamma),       & A((x_i)_i)&=(A_i x_i)_{i\in I_N},\\
    B&\colon\ell_1(\Gamma)\to\ell_\infty^k, & B(z)&=\sum_{i\in I_N} B_i z_i .
  \end{aligned}
\]
For \(x=(x_i)_i\in Z_N\), we have
\(\|Ax\|_1=\sum_{i\in I_N}\|A_i x_i\|_1\le 96\|x\|_{Z_N}\).
For \(z\in\ell_1(\Gamma)\),
\[
  \sum_{i\in I_N}\|B_i z_i\|_\infty
  \le \sum_{i\in I_N}\|z_i\|_1=\|z\|_1<\infty.
\]
Thus the series defining \(B(z)\) converges absolutely in
\(\ell_\infty^k\), and \(\|B(z)\|_\infty\le\|z\|_1\).
Since \(x=\sum_{i\in I_N}\iota_i x_i\) in \(Z_N\), continuity of \(W\) gives
\[
  BAx=\sum_{i\in I_N}B_iA_i x_i
     =\sum_{i\in I_N}W\iota_i x_i=Wx.
\]
Finally, each \(P_m\) is finite and nonempty and each \(L_i\ge 1\) is
finite, so \(\Gamma\) is countably infinite. Enumerating \(\Gamma\)
identifies \(\ell_1(\Gamma)\) isometrically with \(\ell_1\).
\end{proof}

\section{Embeddings of finite sums}\label{sec:copies}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We first establish the finite-sum assertion for \(S\). Fix \(D\ge1\). By Lemma~\ref{lem:expander}, choose an index \(n\) for which
\(c_1(H_n,\sigma_n)>192D\). Set \(k=|H_n|^2\) and take \(N=N(k)\) from
Corollary~\ref{cor:tail}. By definition,
\[
 S=F_N\oplus_1 Z_N,\qquad
 F_N=\left(\bigoplus_{2\le m\le N}\bigoplus_{p\in P_m}E_m\right)_{\ell_1}.
\]
Let \(P_{F_N}\colon S\to F_N\) and \(P_{Z_N}\colon S\to Z_N\) denote the
coordinate projections. Since \(E_n\) and \(F_N\) are finite-dimensional,
the closed ball of radius \(D\) centered at zero in \(\mathcal L(E_n,F_N)\) can be covered by finitely many balls of
radius \(1/2\). Let \(r\) exceed the number of balls in this cover.

Suppose that \(T\colon\ell_1^r(S)\to S\) is a linear embedding of
distortion at most \(D\). By rescaling, we may assume that
\(\norm{v}\le\norm{Tv}\le D\norm{v}\). Let \(p_n^0=(0_m)_{2\le m<n}\in P_n\) be the all-zero prefix.
For \(1\le i\le r\), define \(T_i\colon E_n\to S\) by
\[
  T_i(u)=T\bigl((z_j)_j\bigr),\qquad
  (z_j)_{m,p}=
  \begin{cases}
    u,       & (j,m,p)=(i,n,p_n^0),\\
    0_{E_m}, & \text{otherwise}.
  \end{cases}
\]
Here \(z_j\in S\) is the vector in the \(j\)-th copy of \(S\), and
\((z_j)_{m,p}\in E_m\) is its coordinate indexed by \(m\ge 2\) and
\(p\in P_m\). Since \(\norm{P_{F_N}T_i}\le\norm{T_i}\le D\) for every \(i\)
and the cover contains fewer than \(r\) balls, two of the
operators \(P_{F_N}T_i\) belong to the same ball. For the corresponding indices
\(i\ne j\) we have \(\norm{P_{F_N}(T_i-T_j)}\le1\). Moreover, for \(v\in E_n\), let \(w\in\ell_1^r(S)\) have \(v\) in
coordinate \((i,n,p_n^0)\), \(-v\) in coordinate \((j,n,p_n^0)\),
and zero elsewhere. By the definitions of \(T_i\) and \(T_j\),
we have \((T_i-T_j)v=Tw\). Since \(i\ne j\), the two entries of \(w\)
lie in distinct copies of \(S\), so their norms add. Using the lower
bound \(\norm{Tw}\ge\norm{w}\) from the normalization of \(T\), we obtain
\[
  \norm{(T_i-T_j)v}_S
  = \norm{Tw}_S
  \ge \norm{w}_{\ell_1^r(S)}
  = 2\norm{v}_{E_n}.
\]
Set \(U=P_{Z_N}(T_i-T_j)\). Since \(S=F_N\oplus_1 Z_N\), we have
\[
 \norm{Uv}=\norm{(T_i-T_j)v}-\norm{P_{F_N}(T_i-T_j)v}
 \ge 2\norm{v}-\norm{v}=\norm{v}.
\]
The upper bound follows from \(\norm{T_i},\norm{T_j}\le D\). Thus
\begin{equation}\label{eq:tailcopy}
 \norm{v}\le\norm{Uv}\le2D\norm{v}\qquad(v\in E_n).
\end{equation}

Enumerate the ordered pairs of distinct points of \(H_n\) as
\((x_1,y_1),\ldots,(x_q,y_q)\), where \(q=|H_n|(|H_n|-1)\le k\).
For each \(1\le j\le q\), choose by Hahn--Banach a norm-one functional
\(\varphi_j\in Z_N^*\) such that
\[
  \varphi_j\bigl(U(\delta_{x_j}-\delta_{y_j})\bigr)
  =\bigl\|U(\delta_{x_j}-\delta_{y_j})\bigr\|_{Z_N}.
\]
Define the linear map \(W\colon Z_N\to\ell_\infty^k\) by
\[
  Wz=\bigl(\varphi_1(z),\ldots,\varphi_q(z),
           \underbrace{0,\ldots,0}_{k-q}\bigr)
  \qquad (z\in Z_N).
\]
Since each \(\varphi_j\) has norm one, we have
\(\|Wz\|_\infty=\max_{1\le j\le q}|\varphi_j(z)|\le\|z\|_{Z_N}\).
Now fix \(x\ne y\) in \(H_n\), put \(z=U(\delta_x-\delta_y)\), and
take \(j\) such that \((x_j,y_j)=(x,y)\). By the choice of \(\varphi_j\),
\[
  \|z\|_{Z_N}=|\varphi_j(z)|=|(Wz)_j|
  \le\|Wz\|_\infty\le\|z\|_{Z_N}.
\]
Thus \(\|WU(\delta_x-\delta_y)\|_\infty=\|U(\delta_x-\delta_y)\|_{Z_N}\).
This also holds for \(x=y\), when both sides are zero.
The choice of \(k\) preceded that of \(N\), so Corollary~\ref{cor:tail}
applies to \(W\). Write \(W=BA\) with \(\norm{A}\le96\) and
\(\norm{B}\le1\). Define \(g\colon H_n\to\ell_1\) by \(g(x)=AU\delta_x\).
For \(x,y\in H_n\), \eqref{eq:tailcopy} gives
\[
 \sigma_n(x,y)
 \le\norm{WU(\delta_x-\delta_y)}_\infty
 \le\norm{g(x)-g(y)}_1
 \le192D\,\sigma_n(x,y).
\]
This contradicts the choice of \(n\). Thus no such embedding exists for
any \(r\) exceeding the size of the cover.

To transfer this conclusion to \(E=\F(M)\), let \(J\) be the isomorphism
of Lemma~\ref{lem:product}. Conjugating an embedding
\(\ell_1^r(E)\to E\) by \(J\) on the range and by the coordinatewise
map induced by \(J^{-1}\) on the domain gives an embedding
\(\ell_1^r(S)\to S\). Its distortion is bounded by the original
distortion times \((\norm J\norm{J^{-1}})^2\), independently of \(r\).
The finite-sum assertion for \(E\) follows. Finally, an isomorphic embedding
of \(\ell_1(\N;E)\) into \(E\) would restrict to embeddings of
\(\ell_1^r(E)\) with the same distortion bound for every \(r\).
\end{proof}

\section*{Acknowledgments}
The author used OpenAI's GPT-6.2 Astra to assist with mathematical exploration,
the development and checking of proofs, and the presentation of arguments. The author takes full responsibility for the mathematical content and any
remaining errors.

\end{document}